\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[hidelinks]{hyperref}
\ifdefined\pdfgentounicode\input{glyphtounicode}\pdfgentounicode=1\fi
\hypersetup{pdftitle={Mean exceedance for Bernoulli sums with four equal exceptional weights},pdfauthor={Robert Barritz}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\Pp}{\mathbb P}
\newcommand{\Bin}{\operatorname{Bin}}
\newcommand{\file}[1]{\nolinkurl{#1}}
\begin{document}
\begin{center}
{\fontsize{18}{22}\selectfont Mean exceedance for Bernoulli sums with four equal exceptional weights\par}
\vspace{10pt}
{\large Robert Barritz\par}
\vspace{4pt}
{\small\bfseries Prepared with substantive AI assistance\par}
\vspace{7pt}
{\small Preprint \textperiodcentered\ Version 1 \textperiodcentered\ 1 November 2026\par}
\end{center}

\begin{abstract}
Let $n\ge1$ and let $a,b\ge0$ satisfy $4a+nb=1$.
For independent Bernoulli$(p)$ variables we give a candidate proof that
$\Pp[a(B_0+B_1+B_2+B_3)+b\sum_{i=4}^{n+3}B_i\ge p]\ge p$
for $0\le p\le1/3$, with the strict exceedance event allowed when
$0<p<1/3$. Both orderings of the two weights are covered.
The capacity reduction now admits fractional raw thresholds and an
inactive zero-exception row. Five conditional binomial tails compensate
for one another: complementary reflections reduce the target to a joint
first-and-central-tail inequality, and an adjacent reflection proves it
at every ratio at least four. Classical binomial estimates cover the
remaining ratios for $n\ge148$; an exact, explicitly complete calculation
settles 26,322 residual capacity cases. For unequal positive weights
with $n\le3$, the theorem uses the earlier one-, two- and
three-exceptional candidates after exchanging classes; for $n\ge4$,
it uses classical inputs and local analytic and exact finite arguments.
Together with those earlier candidates, it gives the routine consequence
for two positive weight values when one occurs at most four times. No priority claim or general two-valued theorem is made.
\end{abstract}

\noindent\textbf{Assurance status.}
The main theorem, its analytic components and the combined corollary are
provisional candidate results. A complete written argument, scoped
adversarial AI review and exact computations support these results.
Theorem~\ref{thm:main} itself uses the earlier one-, two- and
three-exceptional candidate theorems for unequal positive weights with
$n\le3$, after exchanging classes. For $n\ge4$ it uses classical inputs
and the local analytic and exact finite arguments. The combined corollary
also uses the earlier candidates. No qualified human mathematical
examination or formal verification of this work is recorded. Complete mechanical checking or
qualified human critical examination of the load-bearing arguments is
still missing before the candidate results can be treated as established.

\section{The result and its mechanism}

For independent Bernoulli$(p)$ variables and nonnegative weights summing
to one, Milojevi\'c and Sudakov~\cite{ms} conjecture
\begin{equation}\label{eq:general}
 \Pp\!\left[\sum_i w_i B_i\ge p\right]\ge p,
 \qquad 0\le p\le\tfrac13.
\end{equation}
We consider two values of the weights, with four coordinates having the
first value. We call these coordinates exceptional and the remaining
coordinates ordinary. This terminology imposes no ordering on their
weights.

\begin{theorem}\label{thm:main}
Let $n\ge1$ be an integer and $a,b\ge0$ satisfy $4a+nb=1$.
For independent Bernoulli$(p)$ variables $B_0,\ldots,B_{n+3}$, put
\[
 S=a\sum_{i=0}^{3}B_i+b\sum_{i=4}^{n+3}B_i.
\]
Then $\Pp[S\ge p]\ge p$ for $0\le p\le1/3$.
For $0<p<1/3$ one also has $\Pp[S>p]\ge p$.
\end{theorem}

The strict-event assertion compares its probability non-strictly with
$p$. It does not assert a positive surplus. The added family beyond
the earlier support-seven and one-, two- and three-exceptional
candidates~\cite{seven,one,two,three} has two positive unequal values,
one occurring exactly four times and the other at least four times,
and arbitrarily large finite support.

\begin{corollary}\label{cor:union}
Inequality~\eqref{eq:general} holds for every finite normalized
nonnegative weight vector whose positive entries take one value, or
exactly two values with at least one value occurring at most four times.
This is a candidate consequence of Theorem~\ref{thm:main} and the earlier
one-, two- and three-exceptional candidates.
\end{corollary}
\begin{proof}
Discard zero coordinates. A single positive weight equals one and gives
the assertion directly. Equal positive weights use
Lemma~\ref{lem:equal-local} and its closed-endpoint limit.
For two positive values, name a class of
size at most four first. Sizes one, two and three use
\cite[Theorem~1]{one}, \cite[Theorem~1]{two} and
\cite[Theorem~1]{three}, respectively; size four uses
Theorem~\ref{thm:main}. Each input includes the non-strict event at the
closed endpoint $p=1/3$.
\end{proof}

This note is part of a small-multiplicity series; the combined
Corollary~\ref{cor:union} organizes its coverage in one statement.

\paragraph{What changes at four exceptions.}
The proof uses a minimax capacity of the original losing subsets.
With $m$ exceptions at capacity bias $t$, a decreasing active row has
exceptional count $i<mt$. Thus for $m=3$ and $t<1/3$ only row zero
can decrease, forcing an integral raw threshold~\cite{three}. At four
exceptions and bias above $1/4$, row one can also decrease. The raw
threshold then has the form $r+d$ rather than an integer, where $d$ is
the exceptional-to-ordinary ratio of the capacity-minimizing weights,
which can differ from the original ratio $a/b$. For
example, at $n=7,d=1/2,R=5/2$, the row maxima are
$2,5/2,2,5/2,2$. The maximum is attained at rows one and three, while
row zero is inactive. The associated bias is $R/(n+4d)=5/18$.
Section~\ref{sec:capacity} retains both threshold phases.

At a capacity endpoint write
\[
 p=\frac{R}{n+4d},\qquad X\sim\Bin(n,p),\qquad Y\sim\Bin(4,p),
 \qquad T_i=\Pp[X>\lfloor R-id\rfloor].
\]
The variables $X,Y$ are independent. Conditioning on $Y$ expresses the
required probability as a weighted sum of five tails. Complementary
reflections show that $T_0+T_4\ge1$, $T_1+T_3\ge1$ and $T_2\ge1/2$
when $d\ge1$. Their weights make the following joint estimate sufficient:
\begin{equation}\label{eq:Cintro}
 6p(1-p)(T_2-\tfrac12)+(1-2p)(4T_1-1)\ge0.
\end{equation}
The simpler demand $T_1\ge1/4$ fails in the upper-bias chamber;
for example $n=12,d=5,R=10,p=5/16$ gives
\[
 T_1=\Pp[\Bin(12,5/16)>5]
     =\frac{19514754484375}{140737488355328}<\frac14.
\]
The resolution is compensation by the central tail, rather than a
uniform bound on the first tail. An adjacent reflection gives
$T_1+T_2\ge1$ for $d\ge4$, which implies~\eqref{eq:Cintro}
throughout that chamber. For $1\le d<4$, estimates at the binomial mean
leave a finite range. Small ratios $d<1$ have separate exact comparisons.

\paragraph{Context and attribution.}
The full weighted question remains conjectural in the inspected
Milojevi\'c--Sudakov version~\cite{ms}. First Proof System~A~\cite{firstproof}
contains losing-family, pivot and coalescence precursors and proves the
non-strict inequality for every vector at biases $2/k$, $k\ge6$.
The non-strict reciprocal-bias coupling already appears in
Alon, Emek, Feldman and Tennenholtz~\cite{aeft}. Complementing the
published Proposition~4.5 of Fokkink, Meester and Pelekis~\cite{fmp}
gives a strict-event reciprocal-bias input used below. Their
Theorem~4.4 has a separated-threshold hypothesis, so it does not directly
settle the present diagonal interval. Capacity minimization,
product-measure propagation and reflected binomial masses are inherited
or classical ingredients, not separate originality claims here.

Tail convolution and shifted binomial comparisons are established
subjects. Fokkink, Papavassiliou and Pelekis~\cite{fpp} compare a
right-skewed integer-valued variable at an integer mode with a
left-loaded independent increment of specified integer mean. The
displayed comparison has a different direction and hypotheses from the
lower bound needed here, particularly at fractional capacity thresholds.
The half-integer Simmons/beta comparison in Helton, Klep, McCullough and
Schweighofer~\cite[Section~10]{hkms} is also adjacent context for the
classical reflection ingredient proved in Lemma~\ref{lem:masses}.
The indexed abstract of Perrin and Redside~\cite{perrin} describes
Simmons-type comparisons. Their original full text could not be read;
possible overlap with the classical reflection ingredient remains an
attribution question, and no originality is claimed for that ingredient.
Abstract evidence alone does not certify the absence of broader overlap.
The bounded source assessment did not locate
an exact predecessor or a demonstrated full-domain implication, but does
not establish priority. The contribution presented here is the complete
four-exceptional candidate family and the integration of fractional
capacity, weighted compensation, adjacent reflection and exact closure.
The union in Corollary~\ref{cor:union} is routine.

\section{Inputs and capacity classification}\label{sec:capacity}

Theorem~\ref{thm:main} itself uses the earlier one-, two- and
three-exceptional candidate theorems at their stated
status~\cite{one,two,three} for unequal positive weights with $n\le3$,
after exchanging the two classes; the combined corollary uses the
corresponding earlier cases as well. For $n\ge4$, the argument uses
classical inputs and this paper's analytic and exact finite arguments.
In particular, its equal-weight input is proved locally in
Lemma~\ref{lem:equal-local} (Appendix~\ref{app:equal}):
\begin{equation}\label{eq:equal}
 \Pp[\Bin(N,p)>Np]\ge p,
 \qquad N\ge1,\quad 0<p<\tfrac13.
\end{equation}
If an input is stated with a non-strict event throughout the interval,
the strict interior follows by a finite-support bridge: for fixed
weights and $u>p$ sufficiently close to $p$, the families
$\{S\ge u\}$ and $\{S>p\}$ coincide. The probability of the latter
fixed family is a polynomial in $u$. Let $u\downarrow p$.
We also use the following source-checked consequence of the published
ALEA edition~\cite[Proposition~4.5]{fmp}:
\begin{equation}\label{eq:quarter}
 \Pp\!\left[\sum_i w_i B_i>\tfrac14\right]\ge\tfrac14
 \quad\text{for every finite }w_i\ge0,\quad\sum_iw_i=1,
 \quad B_i\sim\mathrm{Bernoulli}(\tfrac14).
\end{equation}
This is the complemented reciprocal-bias statement, not an application
of the separated-threshold Theorem~4.4 of that source.

\begin{lemma}[Increasing-event propagation]\label{lem:propagation}
Let $A$ be a fixed increasing event on finitely many bits and
$h(u)=\Pp_u(A)$. If $0<t\le u<1$ and $h(t)\ge t$, then $h(u)\ge u$.
\end{lemma}
\begin{proof}
For a nonconstant event, variance tensorization and the pivotal-bit
derivative formula give
\[
 h(u)(1-h(u))\le u(1-u)h'(u).
\]
Indeed the conditional variance contribution of bit $i$ is
$u(1-u)$ times the probability that it is pivotal, and the sum of those
probabilities is $h'(u)$. Division by positive factors shows that
$\log(h/(1-h))-\log(u/(1-u))$ is nondecreasing. Its value at $t$
is nonnegative. Constant events satisfy the stated implication directly.
This is the classical reliability propagation; no monotonicity of
$h(u)/u$ is asserted.
\end{proof}

It suffices first to work with $n\ge4$, positive weights and an original
bias $0<\alpha<1/3$. If any weight exceeds $\alpha$, success of that
coordinate gives strict exceedance with probability $\alpha$.
Otherwise let $D$ be the family of subsets whose original total weight
is at most $\alpha$. Every singleton belongs to $D$. For row
$i\in\{0,1,2,3,4\}$, let $r_i$ be the greatest allowed ordinary count
in $D$, and omit the row if it is empty. Thus $1\le r_0\le n$,
$r_1\ge0$, and all retained $r_i$ are integers between zero and $n$.

\begin{lemma}[Capacity classification]\label{lem:capacity}
Apart from equal-weight faces and the bias $1/4$ input
\eqref{eq:quarter}, it is enough to prove
\begin{equation}\label{eq:endpoint}
 H:=\Pp[X+dY>R]\ge p,\qquad p=\frac{R}{n+4d}\in(0,\tfrac13),
\end{equation}
where $X\sim\Bin(n,p)$ and $Y\sim\Bin(4,p)$ are independent,
$n\ge4$, $0<d\le R\le n$, $R\ge1$, and the reduced denominator of
$d$ is at most four. There are two possible threshold forms:
\[
 R=r_0\in\mathbb Z,
 \qquad\text{or}\qquad R=r_1+d\quad(r_1\in\mathbb Z).
\]
The second form is needed only when $p>1/4$.
At each such endpoint, active rows of opposite derivative signs exist.
\end{lemma}
\begin{proof}
On the normalized nonnegative simplex minimize the largest weight of a
member of $D$. The objective is the maximum of finitely many linear
functions, so compactness gives a minimum. Permuting within the four
and $n$ coordinate classes preserves $D$. Averaging an optimum over
these permutations does not increase its convex objective, so an optimum
has four equal weights $u$ and $n$ equal weights $v$.
For $\rho=u/v<\infty$, the objective is
\begin{equation}\label{eq:capacityobjective}
 F(\rho)=\max_{i:\,r_i\ge0}\frac{i\rho+r_i}{n+4\rho}.
\end{equation}
Write its minimum as $t$. The original vector is feasible, giving
$t\le\alpha<1/3$. Since $D$ contains all singletons, every normalized
vector gives a positive maximum, in fact at least $1/(n+4)$; thus $t>0$.

The face $\rho=0$ has $n$ equal positive weights, and
\eqref{eq:equal} proves its strict exceedance at bias $t$.
At $\rho=\infty$ the weights are four equal positive weights; its
capacity is an integer multiple of $1/4$. Exceptional singletons belong
to $D$, so $0<t<1/3$ forces $t=1/4$, where equal weights or
\eqref{eq:quarter} apply. Any finite minimizer with $t=1/4$ is covered
directly by~\eqref{eq:quarter} for that minimizing vector.

Consider a finite positive minimizer with $t\ne1/4$. A row has derivative
\[
 \frac{d}{d\rho}\frac{i\rho+r_i}{n+4\rho}
 =\frac{ni-4r_i}{(n+4\rho)^2}.
\]
At an active row its numerator is $(n+4\rho)(i-4t)$, which is
nonzero: the only possible integral $i=4t$ in $0<t<1/3$ is
$i=1,t=1/4$. If all active rows had the same sign, a sufficiently
small movement in the decreasing direction would lower them all while
preserving the inactive gaps. Hence an active decreasing row $k$ and
an active increasing row $j>k$ exist. Below $1/4$ one has $k=0$;
above $1/4$ one has $k=0$ or $1$ and $j\ge2$. Their intersection gives
\begin{equation}\label{eq:intersection}
 d=\frac{r_k-r_j}{j-k}>0,
 \qquad R=kd+r_k,\qquad t=\frac R{n+4d}.
\end{equation}
The reduced denominator of $d$ is at most $j-k\le4$.

For $k=0$, $R=r_0$ satisfies $1\le R\le n$, and row one gives
$d+r_1\le R$, hence $d\le R$. For $k=1$, the increasing active row
has $j\ge2$, so $R=jd+r_j\ge2d$. The inequality $t<1/3$ gives
$n>3R-4d\ge R$. The negative derivative of row one gives
$r_1>n/4\ge1$, so $R>1$. This proves all stated bounds without an
ordering assumption on the original weights.

Finally the full threshold losing family of a minimizing vector contains
$D$. Its strict winning family is contained in $D^c$, so a bound
\eqref{eq:endpoint} implies $\Pp_t(D^c)\ge t$. Lemma~\ref{lem:propagation}
then gives $\Pp_\alpha(D^c)\ge\alpha$, the original strict event.
The same containment argument applies to the faces already disposed of.
\end{proof}

\paragraph{Capacity domain and terminology.}
The \emph{capacity domain} consists of triples $(n,d,R)$ with
\[
 n\in\mathbb Z,\quad n\ge4,\quad 0<d\le R\le n,\quad R\ge1,
 \quad p=\frac{R}{n+4d}\in(0,\tfrac13)\setminus\{\tfrac14\},
\]
where the reduced denominator of $d$ is at most four and either
$R\in\mathbb Z$, or $p>1/4$ and $R-d\in\mathbb Z$.
A \emph{capacity endpoint} is a point in this domain
arising from the minimization above, with active rows of opposite
derivative signs as in Lemma~\ref{lem:capacity}. The \emph{raw threshold}
is $R$; the normalized bias is $p=R/(n+4d)$.
The analytic comparisons below often apply on larger domains, as their
statements specify; the active-row condition is used in the finite
coverage argument.

\section{Small ratios: exact comparisons}\label{sec:small}

In this section assume the domain of Lemma~\ref{lem:capacity} and
$0<d<1$. Write $q=1-p$ and $f_j=\Pp[X=j]$, setting $f_j=0$ outside
$0\le j\le n$. The two threshold phases require different arguments.

\begin{lemma}[Integral thresholds at small ratios]\label{lem:smallint}
If $R=r$ is integral, then $H\ge p$ for every capacity ratio $d<1$.
\end{lemma}
\begin{proof}
The reduced denominator bound leaves exactly
$d\in\{1/4,1/3,1/2,2/3,3/4\}$.
Set $m=\lceil4d\rceil$ and
$E=\Pp[\Bin(n+m,p)>r]$. Since $(n+m)p\ge r$, the event exceeding
the mean is contained in the event exceeding $r$, and~\eqref{eq:equal}
gives $E\ge p$. Conditioning on four exceptional bits and subtracting
the $m$ equal-bit comparison gives the following exact identities:
\begin{align}
 d=\tfrac14:\quad H-E&=(1-q^4-p)f_r;\label{eq:small1}\\
 d=\tfrac13:\quad H-E&=pq^2(2-p)f_r-p^2q(1+p)f_{r-1};\label{eq:small2}\\
 d=\tfrac12:\quad H-E&=pq^2(2-p)f_r-p^2q(1-3p)f_{r-1};\label{eq:small3}\\
 d=\tfrac23:\quad H-E&=pq^3f_r+3p^2q^2f_{r-1}-p^3qf_{r-2};\label{eq:small4}\\
 d=\tfrac34:\quad H-E&=pq^3f_r+3p^2q^2f_{r-1}+3p^3qf_{r-2}.\label{eq:small5}
\end{align}
For example, when $d=1/3$, the exceptional sum is $0,1/3,2/3,1,4/3$.
The conditional cutoff is $r$ at zero successes, $r-1$ at one, two
or three, and $r-2$ at four. Thus
$H=\Pp[X>r]+(1-q^4)f_r+p^4f_{r-1}$.
The comparison with two equal bits has coefficients $2p-p^2$ and
$p^2$ at these atoms, giving~\eqref{eq:small2}. The other identities
follow from their respective five cutoffs in the same way.

The first identity is nonnegative since $1-q^4\ge p$; the last is
nonnegative term by term. For $d=1/3$ and $1/2$, the inequality
$p=r/(n+4d)<1/3$ implies $n\ge3r-1$. The adjacent-atom recurrence
\[
 f_r=\frac pq\frac{n-r+1}{r}f_{r-1}
\]
is valid because $1\le r\le n$. After substitution, the brackets
multiplying $p^2qf_{r-1}$ are respectively
\[
 (2-p)\frac{n-r+1}{r}-(1+p)\ge3-3p,
 \quad
 (2-p)\frac{n-r+1}{r}-(1-3p)\ge3+p.
\]
For $d=2/3$, one has $n\ge3r-2$. If $r=1$, the negative atom
$f_{r-2}$ is zero. If $r\ge2$, substituting
\[
 f_{r-1}=\frac pq\frac{n-r+2}{r-1}f_{r-2}
\]
shows that $3p^2q^2f_{r-1}-p^3qf_{r-2}\ge0$, because
$3(n-r+2)\ge r-1$. This proves all five comparisons.
\end{proof}

\begin{lemma}[The fractional threshold phase]\label{lem:smallfrac}
Suppose $R=\ell+d$, $\ell\in\mathbb Z$, $0<d<1$, and
$1/4<p=R/(n+4d)<1/3$ is a row-one capacity endpoint.
Then $H\ge p$.
\end{lemma}
\begin{proof}
The cutoffs for zero and one exceptional success are both $\ell$;
the other three cutoffs are at most $\ell-1$. Therefore
\[
 H\ge\Pp[X>\ell]+c(p)f_\ell,
 \qquad c(p)=\Pp[Y\ge2]=6p^2-8p^3+3p^4.
\]
Here $c(p)\ge p$: the factor
$c(p)-p=p(3p^3-8p^2+6p-1)$ has a cubic factor increasing on
$[1/4,1/3]$ and equal to $3/64$ at $1/4$.
Consequently $H\ge\Pp[\Bin(n+1,p)>\ell]$.
The capacity bounds give $\ell\ge0$, and $p<1/3$ gives
$n>3\ell-d$, hence $n\ge3\ell$. Moreover
\[
 (n+1)p-\ell
 =\frac{\ell+d(n+1-4\ell)}{n+4d}
 \ge\frac{\ell(1-d)+d}{n+4d}>0.
\]
The equal-binomial strict mean-tail input~\eqref{eq:equal} applies
again and proves the claim. This argument handles every $0<d<1$
in this phase, without an integrality assumption on $R$.
\end{proof}

\section{Reflections and five-tail compensation}\label{sec:reflection}

We now assume $d\ge1$ in the domain of Lemma~\ref{lem:capacity}.
The floor cutoffs are essential because $R$ need not be integral.

\begin{lemma}[Reflected binomial masses]\label{lem:masses}
Let $X\sim\Bin(n,p)$ with $0<p<1/2$ and $f_j=\Pp[X=j]$.
If $0\le i<j\le n$ and $(i+j+1)/2\le p(n+1)$, then $f_j\ge f_i$.
\end{lemma}
This comparison belongs to the classical Simmons-inequality family;
see the adjacent half-integer comparison in~\cite[Section~10]{hkms}.
We give the exact form and proof needed here.
\begin{proof}
Put $N=n+1$ and $c=(i+j+1)/2$. The ratio $f_j/f_i$ is the
product of $p(N-v)/(qv)$ for $v=i+1,\ldots,j$.
Pair $v=c-z$ with $v=c+z$. After clearing positive denominators,
the paired product minus one has numerator
\[
 p^2(N-c)^2-q^2c^2+(q^2-p^2)z^2\ge0.
\]
The first difference is nonnegative because $c\le pN$, and the last
coefficient is positive because $p<1/2$. An unpaired central factor
is also at least one. Multiplying proves the result.
\end{proof}

\begin{proposition}[Complementary reflections and compensation]\label{prop:compensation}
Let $n\ge4$, $1\le d\le R\le n$, $R\ge1$, and
$p=R/(n+4d)<1/3$. Define $T_i=\Pp[X>\lfloor R-id\rfloor]$ for
$X\sim\Bin(n,p)$ and $i=0,\ldots,4$. Then
\begin{equation}\label{eq:pairs}
 T_0\ge1-T_4,\qquad T_1\ge1-T_3,\qquad T_2\ge\tfrac12.
\end{equation}
With $q=1-p$ and $H=\sum_{i=0}^4\binom4i p^iq^{4-i}T_i$, one has
\begin{equation}\label{eq:aggregate}
 H-p\ge(q^4-p^4)T_0+pq(q-p)(4T_1-1)
                 +6p^2q^2(T_2-\tfrac12).
\end{equation}
In particular $H\ge p$ follows from
\begin{equation}\label{eq:C}
 C:=6pq(T_2-\tfrac12)+(q-p)(4T_1-1)\ge0.
\end{equation}
\end{proposition}
\begin{proof}
For cutoffs $s\le t$, pair each lower-tail index $i=s-v$ with
$j=t+1+v$, for $v=0,\ldots,s$. If $s<0$ the lower tail is empty.
Use $(s,t)$ equal to
\[
 (\lfloor R-4d\rfloor,\lfloor R\rfloor),\quad
 (\lfloor R-3d\rfloor,\lfloor R-d\rfloor),\quad
 (\lfloor R-2d\rfloor,\lfloor R-2d\rfloor).
\]
All three pair centres satisfy
\[
 c=\frac{s+t+2}{2}\le R-2d+1,
 \qquad p(n+1)-c\ge d(2-4p)-q\ge1-3p>0.
\]
The last inequality is where $d\ge1$ is used. The largest paired
upper index is $s+t+1\le2R-4d+1<n$, since
$n>3R-4d$ and $R\ge1$. Thus all paired atoms are in support.
Lemma~\ref{lem:masses} compares each upper atom to its lower partner.
Summing $f_{t+1+v}\ge f_{s-v}$ for $v=0,\ldots,s$ gives
$\Pp[X\le s]\le\Pp[X>t]$, because the paired upper indices form
a subset of the upper tail. This gives the first two comparisons
in~\eqref{eq:pairs}; in the
self-pair it gives $\Pp[X>s]\ge\Pp[X\le s]$, or $T_2\ge1/2$.

In the expression for $H$, substitute $T_4\ge1-T_0$ and
$T_3\ge1-T_1$. The constant left after subtracting $p$ and
centering $T_2$ at $1/2$ is $-pq(q-p)$, giving
\eqref{eq:aggregate}. Its last two terms equal $pqC$.
The remaining coefficient $q^4-p^4$ is positive, proving sufficiency
of~\eqref{eq:C}. In particular $T_1\ge1/4$ suffices, but is not necessary.
\end{proof}

We shall use three binomial bounds from the exact version
arXiv:1712.00519v4 of Doerr~\cite{doerr}. For $X\sim\Bin(n,p)$:
\begin{align}
 \Pp[X=j]&<\sqrt{\frac{n}{2\pi j(n-j)}}
       &&(1\le j\le n-1),\label{eq:doerrmass}\\
 \Pp[X>np]&>\frac12-
 \sqrt{\frac{n}{2\pi\lfloor np\rfloor(n-\lfloor np\rfloor)}}
       &&(1/n\le p<1,\ 1\le\lfloor np\rfloor<n),\label{eq:doerrmean}\\
 \Pp[X>np]&\ge\tfrac14
       &&(p<1,\ np\ge\ln(4/3)).\label{eq:doerrquarter}
\end{align}
These are Lemma~6, Lemma~8 and Theorem~10, respectively, of that version.
Only the elementary bound $\pi>3$ is used in the numerical estimates
below; no floating-point approximation enters the proof.

\begin{lemma}[Bias below one quarter]\label{lem:low}
For $d\ge1$ and $0<p<1/4$ in the capacity domain, $H\ge p$.
\end{lemma}
\begin{proof}
Put $k=\lfloor R-d\rfloor$ and $\mu=np=R-4pd$.
Then $\mu>R-d\ge k$. If $k\ge1$, then $\mu>1>\ln(4/3)$;
\eqref{eq:doerrquarter} gives $T_1\ge\Pp[X>\mu]\ge1/4$.
If $k<0$, then $T_1=1$. If $k=0$, the inequalities $R\ge d\ge1$
give $p\ge d/(n+4d)\ge1/(n+4)$, so
$\mu\ge n/(n+4)\ge1/2$. Since
$(1-p)^{-n}\ge1+np$, one has
\[
 T_1=1-(1-p)^n\ge\frac{\mu}{1+\mu}\ge\tfrac13.
\]
Proposition~\ref{prop:compensation} completes all three cases.
The bias $1/4$ was already treated in Lemma~\ref{lem:capacity}.
\end{proof}

\begin{proposition}[Adjacent reflection above one quarter]\label{prop:adjacent}
For $d\ge4$ and $1/4<p<1/3$ in the capacity domain, one has
$T_1+T_2\ge1$, $C\ge1/16$, and hence $H\ge p$.
\end{proposition}
\begin{proof}
Pair the lower tail at $s=\lfloor R-2d\rfloor$ with the upper tail
above $t=\lfloor R-d\rfloor$. If $s<0$ the assertion is immediate.
Otherwise the pair centre satisfies
\[
 c=\frac{s+t+2}{2}\le R-\tfrac32d+1,
 \quad p(n+1)-c\ge d(\tfrac32-4p)-q\ge0.
\]
The final expression decreases with $p$ when $d\ge4$ and at $p=1/3$
is $d/6-2/3\ge0$. The largest upper index is $2c-1$;
the bound $c\le p(n+1)<(n+1)/3$ puts it below $n$.
Lemma~\ref{lem:masses} therefore gives $T_1\ge1-T_2$.
Substitute $T_2\ge1-T_1$ in~\eqref{eq:C}:
\begin{align*}
 C&\ge3pq-(q-p)+\{4(q-p)-6pq\}T_1\\
  &=5p-3p^2-1+(4-14p+6p^2)T_1\ge\tfrac1{16}.
\end{align*}
On $[1/4,1/3]$ the first polynomial increases from $1/16$;
the coefficient of $T_1$ is nonnegative, decreasing to zero at $1/3$.
This is a constant ratio cutoff valid for every $n$, rather than an
asymptotic separation assumption.
\end{proof}

\section{Bounded ratios and exact finite closure}\label{sec:finite}

\begin{lemma}[An analytic cutoff]\label{lem:cutoff}
For $n\ge148$, $1\le d<4$ and $1/4<p<1/3$ in the capacity domain,
one has $T_1>1/4$ and $H\ge p$.
\end{lemma}
\begin{proof}
Let $\mu=np$, $j=\lfloor\mu\rfloor$ and
$k=\lfloor R-d\rfloor$. The identity
$R-d=\mu+d(4p-1)$ gives $0\le k-j\le2$, since
$0<d(4p-1)<4/3$. If $k=j$, then $T_1=\Pp[X>\mu]\ge1/4$
by~\eqref{eq:doerrquarter}; the strict bound below also applies with
no removed atoms. Otherwise obtain $T_1$ from the strict mean-tail by
removing at most two atoms, indexed $j+1,\ldots,k$.

Here $p>1/4\ge1/n$, and $1\le j<n$, so~\eqref{eq:doerrmean} applies.
The floor-mean product satisfies
\[
 j(n-j)\ge(n/4-1)(2n/3)=\frac{n(n-4)}6.
\]
Using $\pi>3$, its error term is less than $1/\sqrt{n-4}$.
Each removed index $i$ satisfies
$i>\mu>n/4$ and $i\le k<\mu+4/3<n/3+4/3$; in particular
$1\le i\le n-1$ and
\[
 i(n-i)\ge\frac{n(n-2)}6.
\]
The mass bound~\eqref{eq:doerrmass} is therefore less than
$1/\sqrt{n-2}$. Whether zero, one or two atoms are removed,
\[
 T_1>\frac12-\frac1{\sqrt{n-4}}-\frac2{\sqrt{n-2}}
      >\frac12-\frac3{\sqrt{n-4}}\ge\frac14,
\]
where $n\ge148$ makes the last inequality valid. The earlier strict
inequalities also cover $n=148$. Apply
Proposition~\ref{prop:compensation}.
\end{proof}

The remaining universe is finite, but the capacity classification must
still be matched to the exact checked predicate. We give that match
explicitly. All arithmetic in this definition is integral.

\begin{proposition}[The complete finite premise]\label{prop:finite}
Consider the following finite set $\mathcal F$ of tuples $(n,A,B,U)$.
Generate
\begin{equation}\label{eq:finitegeneration}
 4\le n\le147,\quad 1\le B\le4,\quad B\le A<4B,
 \quad\gcd(A,B)=1,
 \quad U=rB\ \text{or}\ rB+A\quad(0\le r\le n).
\end{equation}
Deduplicate equal $U$ for each $(n,A,B)$ and retain only
\begin{equation}\label{eq:finitedomain}
 U\le nB,\qquad 4U>nB+4A>3U.
\end{equation}
For each $i=0,\ldots,4$ set $s_i=\lfloor(U-iA)/B\rfloor$ and
call the row active when $0\le s_i\le n$ and $iA+Bs_i=U$.
Finally retain the tuple only if among its active rows there is one
with $ni-4s_i<0$ and one with $ni-4s_i>0$.
Then $|\mathcal F|=26\,322$, and every tuple in $\mathcal F$ satisfies
\eqref{eq:C} at $d=A/B$, $R=U/B$ and $p=U/(nB+4A)$.
Every capacity endpoint left after the preceding analytic cases is
represented in $\mathcal F$.
\end{proposition}
\begin{proof}[Completeness and the exact predicate]
The analytic cases leave $4\le n\le147$, $1\le d<4$ and
$1/4<p<1/3$. Lemma~\ref{lem:capacity} bounds the reduced denominator
by $B\le4$, and the remaining ratio range $1\le d<4$ gives
$B\le A<4B$. The lemma puts $R$ in one of the two threshold phases
in~\eqref{eq:finitegeneration}. Its bound $R\le n$ and bias conditions
give~\eqref{eq:finitedomain}. In particular $U>0$.

For an original active row $i$, equation $id+r_i=R$ becomes
$iA+Br_i=U$, so $r_i=\lfloor(U-iA)/B\rfloor=s_i$.
Its derivative sign is exactly the integer sign of $ni-4s_i$.
Thus both signs required by capacity survive the final filter.
The full threshold family can have additional rows, which do not remove
these active rows. This proves completeness independently of the
enumeration's observed count; retaining more endpoints would also have
been harmless. Deduplication removes repetitions only.

For the actual finite check reduce $p=P/Q$ to lowest terms and put
$W=Q-P$, $D=Q^n$. The exact numerator of $T_i$ is
\[
 S_i=\sum_{j> s_i}\binom nj P^j W^{n-j},
\]
where the sum ranges over $0\le j\le n$ satisfying the cutoff.
Multiplication of~\eqref{eq:C} by the positive integer $Q^{n+2}$
gives exactly the acceptance predicate
\begin{equation}\label{eq:finitepredicate}
 3PW(2S_2-D)+Q(W-P)(4S_1-D)\ge0.
\end{equation}
The retained exact implementations enumerate all tuples above and
check~\eqref{eq:finitepredicate}. All 26,322 pass. One implementation
constructs the binomial atoms by integer recurrence; a separately
written implementation uses direct powers and binomial coefficients.
Both check that the atom sum is $Q^n$, and their canonical input sets
agree. The least value of $C$ over $\mathcal F$ is exactly
\begin{equation}\label{eq:minimum}
 C=\frac{219367}{2000000}>0
 \quad\text{at}\quad n=6,\ d=1,\ R=3,\ p=\frac3{10}.
\end{equation}
The code, outputs, input identities and meaningful positive and negative
controls are supplied in the accompanying support, with entry guide
\file{README.md} and report \file{REPORT.md}.
The finite arithmetic assertion is a load-bearing exact computational
premise. The coverage argument above, rather than the success count,
connects that premise to all unhandled capacity endpoints.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{thm:main}]
For positive weights and $n\ge4$, fix $0<\alpha<1/3$.
After the singleton reduction, Lemma~\ref{lem:capacity} gives an
equal-weight face, a quarter-bias minimizer, or an endpoint
\eqref{eq:endpoint}. The faces and quarter bias are already settled.
If $d<1$, Lemmas~\ref{lem:smallint} and~\ref{lem:smallfrac} cover
the two possible threshold forms. If $d\ge1$ and $p<1/4$, use
Lemma~\ref{lem:low}. For $p>1/4$ use
Proposition~\ref{prop:adjacent} when $d\ge4$,
Lemma~\ref{lem:cutoff} when $1\le d<4,n\ge148$, and
Proposition~\ref{prop:finite} otherwise. In every case $H\ge p$.
Containment and propagation in Lemma~\ref{lem:capacity} return to the
original weights and bias $\alpha$.

If $a=0$, $b=0$ or $a=b$, the positive weights are equal and
\eqref{eq:equal} applies. If $1\le n\le3$ and the two positive
values differ, exchange the classes and use the inherited theorem with
$n$ exceptional weights and four ordinary weights~\cite{one,two,three}.
The finite-support bridge gives its strict interior form as needed.
This proves $\Pp[S>p]\ge p$ throughout $0<p<1/3$ in every case.

At $p=0$ the non-strict assertion is immediate. For the endpoint fix
the weights and let $\mathcal U$ be the subsets of weight at least
$1/3$. Finiteness of the subset sums implies that, for $u<1/3$
sufficiently close to $1/3$, the strict exceedance family at threshold
$u$ equals $\mathcal U$. Its probability is a polynomial in $u$ and
is at least $u$ by the interior result. Letting $u\uparrow1/3$ proves
$\Pp_{1/3}(\mathcal U)\ge1/3$. No strict-event conclusion at
$p=1/3$ has been used or claimed.
\end{proof}

\section{Scope, further extensions, and assurance}

\paragraph{Scope and further directions.}
The theorem covers arbitrary finite $n$, real nonnegative $a,b$ and
both weight orderings under its stated normalization. The corollary is
the attributed union with earlier candidate theorems. Two unequal
positive classes both of multiplicity at least five, unequal exceptional
coordinates and a uniform positive surplus are outside this result.
The unbounded range is covered by the analytic reductions and bounds;
the exact calculation supplies only the explicitly delimited residue.
A scalable comparison for more exceptional coordinates and stronger
assurance of the existing analytic dependencies are separate directions.

\paragraph{Research standard, status and verification.}
The author uses his own published \emph{AI Assisted Mathematical
Research Public Release Standard} (AIM-R), normative version~2.6,
editorial edition~2~\cite{aimr}, as a research and verification protocol.
It is not external accreditation. This new paper also follows the
separately published organization and readability companion~\cite{guide}.
The main theorem, its analytic components and the corollary retain
candidate status; the finite premises have exhaustive exact computational
support. AI examination reconstructed the
capacity classification, real-threshold reflections, small-ratio
identities, adjacent comparison, analytic cutoff and finite completeness.
The 26,322-case premise has two in-package implementations with
different probability kernels, sharing the proof specification, disclosed
expected answer, provider family and Node/BigInt stack. The 234-case
Appendix~\ref{app:equal} premise has one in-package implementation,
using integer convolution; a reviewer-side Python implementation
reproduced all 234 row margins exactly, without a local replay of that
Python script. No formal verification or
qualified human mathematical examination is recorded. No human expert
or proof assistant has checked the analytic arguments. Before those
arguments and the inherited candidate inputs can be treated as
established, they still need complete checking by a qualified human,
mechanical verification, or a documented combination, as specified in
Section~2 of the AIM-R standard. The $n\ge4$ argument uses the local
equal-binomial proof in Appendix~\ref{app:equal}; the inherited
candidate inputs remain needed for unequal positive weights with
$n\le3$ and for the combined corollary. The matching assurance record,
\file{assurance.json}, maps claims and dependencies to the completed
checks and remaining verification needed. Passing a finite checker does
not verify the infinite-range argument.

\paragraph{AI assistance and actual human assessment.}
OpenAI Codex assisted with proof development, programming, literature
assessment, participating examination and exposition. Earlier candidate
inputs include AI contributions and reviews at their own recorded scope;
they do not supply a new review of this paper.
Claude (Anthropic) provided adversarial AI review of the R1 proof and
a focused R2 follow-up on Lemma~\ref{lem:equal-local} and its integration.
The follow-up used the same model family and was anchored on the R1
review; it is not an independent second opinion on the unchanged proof.
Exact self-reported model identity and examination scope are in the report.
Robert Barritz directed
scope and checking and retains publication and correction responsibility.
No qualified human mathematical examination of this work is recorded.
The report records the exact scope and exposure of participating checks
and any separate exposition or adversarial review; AI assessment does
not constitute a human reading.

\paragraph{Tools and computational resources.}
The decisive finite computations use exact JavaScript BigInt arithmetic
in Node.js, with no floating-point acceptance predicate. No theorem
prover, solver, accelerator, network access or external AI service is
needed to replay those computations. LaTeX produces the article.
The report gives software versions, controls, measured local costs at
their actual scope, and shared software trust assumptions. AI-service
inference resources were not measured.

\paragraph{Reproducibility and supporting material.}
The accompanying package is\par\noindent
\file{four_exceptional_support_r3.zip},
Version~1 (internal preparation R3). Its entry guide is
\file{README.md}; the \emph{Verification and Reproducibility Report},
R3, is \file{REPORT.md}. The matching assurance record is
\file{assurance.json}.
The package supplies the exact article and source, the finite checker,
the separate implementation, exact outputs, controls, dependency and
source records, and reproduction instructions. The entry point
\file{verify_package.mjs} separates quick inspection (\texttt{--quick}),
full decisive replay (\texttt{--all}), semantic controls
(\texttt{--controls}) and printing source-coverage limits
(\texttt{--sources}). File identities are checked by the common
manifest gate in every mode. The claim and dependency maps are
\file{CLAIMS.md}, \file{claim-ledger.json} and \file{COVERAGE.md}.
The report distinguishes identity checks from execution of a decisive
mathematical route.
The argument is inspectable without private AI conversations.

\paragraph{Reuse and declarations.}
Original material is offered under CC0~1.0 Universal. Third-party
material retains its applicable rights; cited source PDFs are not
redistributed merely because they were inspected. The support rights
record distinguishes original artifacts from outside sources.

\paragraph{Corrections.}
Reports may be submitted at
\href{https://tally.so/r/XxVr7O}{\texttt{https://tally.so/r/XxVr7O}},
identifying this edition and the affected statement. Released editions
will be preserved and substantive corrections linked to the versions
they affect. The supporting Control Sheet identifies responsibility and
the protocol's response process.

\appendix
\section{A local equal-binomial input}\label{app:equal}

The following classical-estimate and exact-finite argument supplies
\eqref{eq:equal} without using the earlier candidate theorems.

\begin{lemma}[Equal-binomial strict mean tail]\label{lem:equal-local}
For every integer $N\ge1$ and every $0<p<1/3$,
\[
 \Pp[\Bin(N,p)>Np]\ge p.
\]
Consequently $\Pp[\Bin(N,p)\ge Np]\ge p$ for $0\le p\le1/3$.
\end{lemma}
\begin{proof}
Put $X\sim\Bin(N,p)$ and $q=1-p$. First suppose $0<p\le1/4$.
If $Np\ge\ln(4/3)$, Doerr's bound~\eqref{eq:doerrquarter} gives
$\Pp[X>Np]\ge1/4\ge p$. Otherwise $Np<\ln(4/3)<1$, so
\[
 \Pp[X>Np]=\Pp[X\ge1]=1-q^N\ge1-q=p.
\]

For $1/4<p<1/3$ and $N\ge40$, put $j=\lfloor Np\rfloor$.
Then $p>1/4\ge1/N$, $1\le j<N$, and
\[
 j>N/4-1>0,\qquad N-j>2N/3,\qquad
 j(N-j)\ge\frac{N(N-4)}6.
\]
Thus~\eqref{eq:doerrmean}, with $\pi>3$, gives
\[
 \Pp[X>Np]>\frac12-\frac1{\sqrt{N-4}}
              \ge\frac13>p.
\]
The penultimate inequality includes $N=40$, where its two sides agree;
the preceding inequality remains strict.

It remains to treat $1\le N\le39$. Check each integer pair
\[
 1\le N\le39,\qquad 1\le k,\qquad 3k<N
\]
at the critical bias $t=k/N$. There are exactly
$\sum_{N=1}^{39}\lfloor(N-1)/3\rfloor=234$ such pairs.
The required comparison is
\begin{equation}\label{eq:equal-finite}
 \sum_{j=k+1}^{N}\binom Nj k^j(N-k)^{N-j}
       \ge kN^{N-1}.
\end{equation}
Dividing by the positive integer $N^N$ shows that this is exactly
$\Pp_t[X\ge k+1]\ge t$. All 234 comparisons pass exact integer
checking. The least probability minus $t$ is $3/256$, at $N=4,k=1$.
The support supplies the complete list and results in
\file{f13_check/critical_output.json}, with checker
\file{f13_check/check_critical.mjs}. Successive multiplication of
$(N-k)+kz$, $N$ times, computes the atom numerators using integer
coefficient convolution; their sum is checked to be $N^N$.
The checker tests the strict tail and the integer predicate
$N\sum_{j>k}a_j-kN^N\ge0$, where $a_j$ is the coefficient of $z^j$.
This is~\eqref{eq:equal-finite} multiplied by $N$.

To pass from these critical biases to every real $p$ in the interval,
first dispose of $0<p<1/N$ by $1-q^N\ge p$ as above.
Otherwise put $k=\lfloor Np\rfloor\ge1$ and $t=k/N$.
Since $p<1/3$, one has $3k<N$, so the checked comparison applies.
Throughout the half-open interval $t\le p<(k+1)/N$, the strict
mean-tail event is the fixed increasing event of at least $k+1$
successes. Lemma~\ref{lem:propagation} transfers its probability
bound from $t$ to $p$. This includes the left endpoint and uses no
continuity across the moving threshold's jumps. For $N\le3$ there
are no positive critical biases below $1/3$, and the first interval
already covers every required $p$.

Finally the non-strict statement at $p=0$ is immediate. As $u$ tends
to $1/3$ from below, the strict count event at threshold $Nu$ is,
for all sufficiently close $u$, the fixed event of count at least
$N/3$. Its probability is a polynomial in $u$, so its lower bound
$u$ passes to the limit. No strict-event assertion at $p=1/3$ follows;
indeed $N=3$ gives strict mean-tail probability $7/27<1/3$.
\end{proof}

\end{document}